\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,booktabs}
\usepackage{tikz}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{
 pdftitle={Multiplicative comparisons of bipartite graph densities},
 pdfauthor={Mack Grenfell},
 pdfsubject={Developed and written with OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
 pdfkeywords={homomorphism densities, almost-entropic cone, graph inequalities, OpenAI Codex},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-14pt plus -3pt minus -2pt}%
 {6pt plus 1pt}{\large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\Ent}{\mathcal E}
\newcommand{\FF}{\mathbf F}
\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{\mathcal H}
\newcommand{\pos}{\R_{\ge 0}}

\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\cl}{cl}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Multiplicative comparisons of\\bipartite graph densities\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 31 December 2026}\par}
\vspace{11pt}
\small\textbf{Abstract.}
Which nonnegative exponents make a product of graph densities at least
the same power of a reference density on every finite host?
The possible answers are exactly the systems of rational homogeneous
linear inequalities that a program can list. We realize each system
with connected bipartite graphs having the same degree sequence on
each side. Each graph satisfies Sidorenko's inequality. Even regular
bipartite hosts detect every failure. We prove a transfer from entropy
vectors to log density ratios and apply Chen's universal image theorem.
Three graphs can have a noncomputable sharp exponent. For four graphs
the first-order theory of the valid exponents can be as hard as
full second-order truth.\par
\endgroup

\section{Which comparisons hold?}
All graphs are finite, simple and undirected. A host $G$ has at least
one vertex. Write $v(F)$ and $e(F)$ for the numbers of vertices and
edges, and $t(F,G)=\hom(F,G)/v(G)^{v(F)}$ for the probability that a
uniform random vertex map preserves edges. For an ordered list
$\FF=(F_0,\ldots,F_d)$ let $S(\FF)$ consist of the $\lambda\in\pos^d$
for which every host satisfies
\begin{equation}\label{comp}
 \prod_{j=1}^d t(F_j,G)^{\lambda_j}
 \ \ge\ t(F_0,G)^{\lambda_1+\cdots+\lambda_d}.
\end{equation}
A factor with exponent zero is one, even at zero density. A set is
computably enumerable (c.e.) if a program lists it, with repetitions
and arbitrarily long gaps allowed.

\begin{theorem}\label{main}
Fix integers $d,b\ge1$. As $\FF$ varies, the sets $S(\FF)$ are exactly
\begin{equation}\label{systems}
 \bigl\{\lambda\in\pos^d:\ \langle a,\lambda\rangle\ge0
                    \text{ for every }a\in D\bigr\},
 \qquad D\subseteq\Q^d\ \text{c.e.}
\end{equation}
Both conversions are effective. Given the program, one can take
$b$-vertex-connected bipartite graphs of diameter at most three with
the same degree multiset on each corresponding side. Each side has
at least $b$ vertices adjacent to the entire other side. In each graph there exists a set of at most $C(d,b)$ vertices whose removal leaves components of order at most $C(d,b)$.
For this list it suffices to test \eqref{comp} on regular bipartite
hosts of vertex connectivity at least $b$ and diameter at most three.
For every nonzero valid weight, equality holds precisely on disjoint
unions of complete bipartite graphs and isolated vertices.
\end{theorem}

In particular the patterns have equal orders and equal edge counts.
Each satisfies $t(F_j,G)\ge t(K_2,G)^{e(F_j)}$ by the theorem of
Conlon, Fox and Sudakov \cite{cfs}. The reference graph varies in our
construction. We make no claim about deciding this last inequality
for a single input pattern.

\topic{Logarithmic form}
For bipartite patterns and hosts with at least one edge, all
counts are positive since each pattern maps to an edge. Write
\[
 r_\FF(G)=\left(\log\frac{t(F_j,G)}{t(F_0,G)}\right)_{j=1}^d,\qquad
 C_D=\cone\bigl(D\cup\{e_1,\ldots,e_d\}\bigr),
\]
where the $e_j$ are the coordinate vectors, $\cone$ uses finite
nonnegative real combinations including zero, and logs are natural.
Let $\HH_b$ be the regular bipartite hosts specified in
Theorem~\ref{main}. We will prove the stronger assertion
\begin{equation}\label{raw}
 r_\FF(G)\in C_D\quad(e(G)>0),\qquad
 \cl\{s\,r_\FF(G):s\ge0,\ G\in\HH_b\}=\cl C_D .
\end{equation}
We also determine the finite conic hull itself. For the constructed
patterns,
\begin{equation}\label{interior}
 \cone\{r_\FF(G):G\in\HH_b\}
 =\cone\{r_\FF(G):e(G)>0\}
 =\{0\}\cup\operatorname{int}(\cl C_D).
\end{equation}
Thus a nonzero boundary vector can occur as a limit of rescaled
vectors even though no finite conic combination gives it.

\topic{Earlier work}
Hatami and Norine \cite{hn} proved undecidability for linear combinations
of densities. Products lead instead to linear inequalities after taking
logs, as in the study of tropical graph profiles by Blekherman,
Raymond, Singh and Thomas \cite{brst}. The two-pattern domination
exponents in \cite{kr,brrw} compare powers of two counts or densities.
The exponents below interpolate between patterns against a third one.

Chen \cite[Theorems 3 and 6]{queries} proved co-r.e.-completeness for
two connected patterns of equal order and size, diameter two and
bounded tree-depth. He also encoded nonhalting by monomials in four
fixed densities and obtained a nonsemialgebraic tropicalization.
His construction uses a six-clique to remove colours.
We use his duplication and block operations \cite[\S7]{queries}.
Keeping a separate colour for each coordinate permits direct incidence
edges. Extra leaves equalize degrees, and common neighbours let the
degrees enforce colours in a limit. This preserves bipartiteness and
all the ratios at once. For related entropy constructions on faces
and projections of tropical profiles see also the research drafts
\cite{hexface,hexthree}.

\topic{The entropy input}
For $n$ finite-valued random variables write $h_X(A)=H(X_A)$, where
$X_A=(X_i)_{i\in A}$, $A\subseteq[n]=\{1,\ldots,n\}$, and
$h_X(\varnothing)=0$. Let $\Ent_n$ be the closed conic hull of all
such vectors, with no bound on alphabet sizes. We use this special
case of Chen's universal image theorem \cite[Theorem 1 and \S4]{images}.

\begin{quote}\small
For $d\ge1$ there is an effective $N=N(d)$ such that, from an
enumeration of a rational set in $\Q^d$ containing the coordinate
vectors, one can compute an integer matrix $L$ with $d$ rows and
$2^N-1$ columns such that the closure of $L(\Ent_N)$ equals
the closed conic hull of that set.
\end{quote}
The effectiveness qualification matters. Chen needs the span and
interior data for a general nonzero cone. We first print the basis
vectors. The span is then $\R^d$, and the closed ball of radius $1/2$
about $(1,\ldots,1)$ is in their cone, including when $D$ is empty.
Changing the logarithm base leaves $\Ent_N$ unchanged. Chen also
proves exact realization before closure \cite[Theorem 4]{images}.
The closed version suffices even for \eqref{interior}.

\section{From an entropy image to graphs}\label{sec:transfer}
We give the graph construction independently of the image theorem.

\begin{theorem}\label{transfer}
Let $L$ be any integer matrix on the nonempty entropy coordinates
of $N\ge1$ variables, with $d\ge1$ rows, and put
$C=L(\Ent_N)+\pos^d$. For $b\ge1$ one can effectively construct a
list with the graph properties in Theorem~\ref{main}, now with the
deletion and component bounds depending only on $N,d,b$, satisfying
\eqref{raw} and \eqref{interior} with $C$ in place of $C_D$.
\end{theorem}

To ensure $\pos^d\subseteq L(\Ent_N)$, first replace $Lh$ by
$L(h|_{[N]})+(h(\{N+j\}))_{j=1}^d$ on $N+d$ variables.
The image is exactly $C$, by restriction in one direction and
extension by constants followed by addition of independent
single-coordinate entropy rays in the other. Rename the resulting
matrix and number of variables $L$ and $N$.

\newpage
\topic{Entropy conventions}
For a finite law $p$ write $H(p)=-\sum_{p_a>0}p_a\log p_a$.
Conditional entropy is the mean entropy of the conditional laws.
Factoring a joint probability gives
$H(X,Y)=H(X)+H(Y\mid X)$. Concavity of $-u\log u$ shows that
conditioning reduces entropy on average, and that a law on $m$
points has entropy at most $\log m$. We use
$I(X;Y)=H(Y)-H(Y\mid X)$.

\topic{Balance}
A row $\sum_A c_A h(A)$ is balanced if $\sum_{A\ni i}c_A=0$
for every $i$. We give the details of the balancing argument of
Chan \cite{chan}, in the form used by Chen \cite[Lemma 5]{queries}.
Call a law quasi-uniform if every subtuple is uniform on its support.

\begin{lemma}\label{bal}
The cone $\Ent_n$ is generated, up to closure, by quasi-uniform laws.
There is an effective balanced integer matrix $E$ on $2N$ variables
with $E(\Ent_{2N})=L(\Ent_N)$.
\end{lemma}
\begin{proof}
For a rational joint law take the uniform distribution on words of
length $m$ with that empirical law, reading one word per coordinate.
Take $m$ through multiples of a common denominator. Every projected
word has the prescribed marginal type, and permutations of positions
act transitively on that type class. Hence the projection is uniform
there. For marginal frequencies $p_a$ its entropy is
$\log(m!/\prod_a (mp_a)!)=mH(p)+O(\log m)$ for fixed alphabet.
Divide by $m$ and approximate arbitrary finite laws by rational ones.

For $I=[n]$ put $\delta_i(h)=h(I)-h(I\setminus\{i\})$ and
\[
 (Bh)(A)=h(A)-\sum_{i\in A}\delta_i(h).
\]
We claim $B\Ent_n\subseteq\Ent_n$. For a quasi-uniform tuple $X$,
each fibre of $X_i$ given $X_{-i}$ (all other entries) is uniform
of the same size $m_i=\exp\delta_i(h_X)$. Give each possible value
of $X_i$ an independent uniform label in $[m_i]$. On any fibre the
expected collision probability of the label is
$1/m_i+(1-1/m_i)/m_i\le2/m_i$, by considering two independent
draws. Since $H(p)\ge-\log\sum p_a^2$, Jensen's inequality over
fibres and labellings gives a fixed label function $Z_i$ of $X_i$
with $H(Z_i\mid X_{-i})\ge\log m_i-\log2$.

Choose these functions separately and write $Z=(Z_i)_i$.
In the chain expansion of $I(X_A;Z)$, the $i$th term is
$H(Z_i\mid Z_{<i})-H(Z_i\mid Z_{<i},X_A)$.
For $i\in A$ it differs from $\log m_i$ by at most $\log2$.
Otherwise it lies in $[0,\log2]$, since all conditioning data then
come from $X_{-i}$. Thus $(H(X_A\mid Z))_A$ differs from $Bh_X$
by at most $n\log2$ in each coordinate. It is a convex combination
of entropy vectors. Apply this argument afresh to independent powers
of $X$ and divide by the power. This proves the claim by linearity
and closure.

On $2N$ entries let $P$ group consecutive pairs, taking the entropy
of the union of the selected pairs. Put $E=LPB$. Each coordinate
of $Bh$ is balanced, since $\delta_i$ has coefficient sum one at $i$
and zero elsewhere. Grouping maps $\Ent_{2N}$ into $\Ent_N$.
Conversely doubling every entry by an identical copy makes each
$\delta_i$ zero and restores the original vector under $P$. These
linear operations extend by conic combinations and closure.
\end{proof}

\section{One reference count for all rows}\label{sec:counts}
Set $n=2N$ and write $E_j(h)=\sum_{\varnothing\ne A\subseteq[n]}c_{jA}h(A)$.
We first construct coloured bipartite graphs $P_0,\ldots,P_d$.
Their left vertices are variables, with colour $V_i$ for coordinate
$i$. On the right there is a colour $R$ of scope $[n]$, a colour
$U_A$ of scope $A$ for every nonempty $A$, and a leaf colour $W$.
In particular $R$ and $U_{[n]}$ are distinct. An occurrence of a
scope has one edge to each of the indicated variables.

\topic{Blocks}
A block has one variable of each coordinate, one $R$ and one of
each $U_A$. Start with $k$ disjoint blocks, where
\[
 k\ge 3+\max_j\sum_A\bigl(\max(c_{jA},0)+2\max(-c_{jA},0)\bigr).
\]
We may increase $k$ later. Keep the blocks unchanged for $P_0$.
To form $P_j$, use fresh blocks for each unit of each coefficient,
as in \cite[\S7.1]{queries}.
\begin{itemize}\setlength\itemsep{2pt}\setlength\parskip{0pt}
\item For a positive unit at $A$, detach the occurrence $U_A$ in
one block. Give it new variables of the corresponding colours,
one for each $i\in A$, leaving the original variables in place.
\item For a negative unit at $A$, identify the variables of two
blocks coordinate by coordinate on $A$ alone. Keep all occurrence
vertices, even those with identical neighbourhoods.
\end{itemize}
In each $P_j$ with $j>0$, use three further blocks for one positive
and one negative unit at $A=[n]$. These cancel as entropy terms.
They will control equality in Section~\ref{sec:pin}. Leave every
unused block unchanged. As an example, the row
$h(\{1\})+h(\{2\})-h(\{1,2\})$ itself uses four blocks. Two detachments create one new
variable of each coordinate and a single identification removes one
of each. The change in entropy will be mutual information.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small,inner sep=1.6pt},
  var/.style={circle,draw=black,fill=black,inner sep=1.95pt},
  atom/.style={fill=white},wire/.style={draw=coal,line width=.6pt},
  heading/.style={font=\small\scshape,text=coal}]
 \foreach \shift/\titletext in {0/One block,5.15/Detachment,10.3/Identification}{
   \begin{scope}[xshift=\shift cm]
    \node[heading] at (0,1.67) {\titletext};
    \foreach \s/\i in {-1/1,1/2}{
      \draw[wire] (\s,0)--(0,1.05);
      \ifdim\shift pt<8pt
        \draw[wire] (\s,0)--(1.95*\s,0);
        \node[atom] at (1.95*\s,0) {$U_{\i}$};
      \else
        \foreach \y in {-.64,.64}{
          \draw[wire] (\s,0)--(1.95*\s,\y);
          \node[atom] at (1.95*\s,\y) {$U_{\i}$};
        }
      \fi
      \ifdim\shift pt=5.15pt
        \draw[wire] (\s,-.90)--(0,-.90);
        \node[var] at (\s,-.90) {};
        \node at (1.40*\s,-.90) {$x'_{\i}$};
      \else
        \draw[wire] (\s,0)--(0,-1.05);
      \fi
      \ifdim\shift pt>8pt
        \draw[wire] (0,.35)--(\s,0)--(0,-.35);
      \fi
      \node[var] at (\s,0) {};
      \node at (1.08*\s,-.42) {$x_{\i}$};
    }
    \node[atom] at (0,1.05) {$R$};
    \ifdim\shift pt=5.15pt
      \node[atom] at (0,-.90) {$U_{12}$};
    \else
      \node[atom] at (0,-1.05) {$U_{12}$};
    \fi
    \ifdim\shift pt>8pt
      \node[atom] at (0,.35) {$R$};
      \node[atom] at (0,-.35) {$U_{12}$};
    \fi
   \end{scope}
 }
\end{tikzpicture}
\par\medskip
\begin{minipage}{.96\linewidth}\small
\textbf{Figure 1.} The two operations on the full set for $n=2$.
The middle and right graphs together use three blocks. Dots mark
variables. Each $R$ or $U$ marks one occurrence. The variables in
the left graph will get three leaves each, those in the right graph none.
\end{minipage}
\end{figure}

\topic{Equalizing the degrees}
Every coordinate has $k+\sum_{A\ni i}c_{jA}=k$ variables. Put
$r=1+2^{n-1}$, the original degree of a variable. Before adding
leaves the degrees in colour $V_i$ sum to $kr$, and no degree
exceeds $2r$. At each variable of current degree $a$, append
$2r-a$ private leaves of colour $W$. Do this also in $P_0$.
These are ordinary vertices, each joined only to its variable.
Thus we have the following common data.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Colour & Number of vertices & Degree & Side\\
\midrule
$V_i$ (each $i$) & $k$ & $2r$ & left\\
$R$ & $k$ & $n$ & right\\
$U_A$ (each $A$) & $k$ & $|A|$ & right\\
$W$ & $nkr$ & $1$ & right\\
\bottomrule
\end{tabular}
\end{center}
Every component comes from at most two blocks and their leaves.
The operations produce simple graphs, since no occurrence ever
meets a variable twice. The number of vertices in any component
is bounded in terms of $n$ alone.

\topic{Weighted counts}
Before leaf padding, the common-law inequality and simultaneous equality on quasi-uniform supports are Chen's argument \cite[\S7.1, (G2)]{queries}. We track the extra factors from the leaves.
In a coloured target each colour $c$ has a finite state set $B_c$,
and a state $x$ has activity $a_c(x)\ge0$. Each pair of states
has a nonnegative symmetric interaction, allowed to depend on both
colours. Sum over colour-preserving assignments the product of all
vertex activities and all edge interactions. Denote the value for
$P_j$ by $q_j$. The state sets may always be made disjoint by tags.
After fixing the variables, each right vertex can be summed out
independently. For $R$ and $U_A$ this gives functions $f_R(x)$
and $f_A(x_A)$, common to all occurrences. A leaf at coordinate
$i$ gives a function $w_i(x_i)$. In particular $q_0=z^k$ with
\begin{equation}\label{block}
 B(x)=f_R(x)\prod_{A\ne\varnothing}f_A(x_A)
       \prod_{i=1}^n a_{V_i}(x_i)w_i(x_i)^r,\qquad z=\sum_x B(x).
\end{equation}

\begin{lemma}\label{partition}
If $z>0$, give $X$ the law $B(x)/z$. Then all $q_j>0$ and
\begin{equation}\label{ineq}
 \log(q_j/q_0)\ \ge\ E_j(h_X)\qquad(1\le j\le d).
\end{equation}
For any quasi-uniform $X$ there is a coloured target with unit
activities and zero-one interactions attaining equality in every
coordinate with this law.
\end{lemma}
\begin{proof}
Construct a random assignment of the variables. In an ordinary
block take $X$. In a detached block take $X$ on the original
variables and an independent copy of $X_A$ on the fresh ones.
In an identified pair first sample $X_A$, then complete both
tuples independently given $X_A$. Use independence between
operations. By the entropy chain rule, the changes from independent
blocks are $+H(X_A)$ for detachment and $-H(X_A)$ for identification,
the latter since $H(X_A)+2H(X\mid X_A)=2H(X)-H(X_A)$.
The assignment therefore has entropy $kH(X)+E_j(h_X)$.

Each occurrence still sees its original marginal, as does every
variable of a given coordinate. Crucially there are exactly $kr$
leaf factors at coordinate $i$ in every graph. Each sees the law
of $X_i$ even when several use the same variable. Hence the
expected logarithm of the product of all factors after summing out
the right vertices is $k\E\log B(X)$. Every factor used is positive
almost surely by its marginal in \eqref{block}. For a nonnegative
weight $f$ and a random assignment $Y$ of law $\pi$ supported where
$f>0$, Jensen gives
\[
 \log\sum_y f(y)\ \ge\ \log\E\frac{f(Y)}{\pi(Y)}
 \ \ge\ \E\log\frac{f(Y)}{\pi(Y)}=H(Y)+\E\log f(Y).
\]
Equality throughout requires full coverage of the positive support
and a constant ratio there, i.e.\ $\pi=f/\sum_y f(y)$.
Here $H(X)+\E\log B(X)=\log z$, so the right side is
$k\log z+E_j(h_X)$, proving \eqref{ineq}.

For equality take coordinate values as variable states. Use one
$R$ state per tuple in $\supp X$ and one $U_A$ state per tuple
in $\supp X_A$. Join each tuple state precisely to its coordinate
values in the indicated colours. A single $W$ state joins all
variable states. Thus the right factors are support indicators
and the leaves have factor one. Each occurrence with an allowed
tuple has exactly one choice of state. Write $M=|\supp X|$ and
$M_A=|\supp X_A|$. A detached block has $MM_A$ assignments and an
identified pair has $M_A(M/M_A)^2$, by uniform fibres. The
reference count is $M^k$, and $\log M_A=H(X_A)$ gives equality.
\end{proof}

\section{Removing the colours}\label{sec:pin}
Write $\rho_c$ for the common degree in colour $c$. Number the
old colours $1,\ldots,\ell$, let $\Delta=\max_c\rho_c$ and put
$p=\max(3,b)$. Choose
\[
 L_c=\Delta+c-\rho_c,\qquad D_c=\rho_c+L_c+p=\Delta+c+p .
\]
For each $c$ add $L_c$ common neighbours on the opposite side,
each joined to all vertices of colour $c$. Add $p$ more vertices
on each side, each adjacent to every vertex on the opposite side,
including the new ones. Forget the colours to obtain $F_j$.

Take $k>\Delta+\ell+p$ in all patterns. The old vertices of
colour $c$ have degree $D_c$, and all added vertices have degree
at least $k$. Their number depends only on $n,b$. Their degrees
and sides agree across patterns by the table. Deleting them
leaves $P_j$. After fewer than $b$ deletions a universal vertex
survives on either side, so the remaining graph is connected
and has diameter at most three. The deletion property also bounds
tree-depth. In a rooted tree one may put the added vertices on
one chain and hang a chain for each component below it, so every
edge joins comparable vertices.

\newpage
\topic{All hosts}
Fix a host $G$ with an edge and sum over homomorphisms $\alpha$
of the induced graph on the added vertices into $G$. For each
old colour take a copy of $V(G)$ as states and use adjacency as
interaction. The activity of a state is one if it is adjacent to
all the required images of added vertices and zero otherwise.
The extension counts are exactly $q_j(\alpha)$ from
Lemma~\ref{partition}. In particular
$\hom(F_j,G)=\sum_\alpha q_j(\alpha)$. Give $\alpha$ probability
$q_0(\alpha)/\hom(F_0,G)$, which is defined since $F_0$ maps to
an edge. On this support all the other counts are positive.
Equal orders, omission of any extra numerator terms, and concavity
of $\log$ give
\begin{equation}\label{jensen}
 r_\FF(G)_j\ \ge\ \log\E_\alpha\frac{q_j(\alpha)}{q_0(\alpha)}
 \ \ge\ \E_\alpha\log\frac{q_j(\alpha)}{q_0(\alpha)}
 \ \ge\ E_j(\E_\alpha h_{X^\alpha}).
\end{equation}
Here $X^\alpha$ is the block law for that choice of $\alpha$.
The same probability and laws work for all $j$. The average vector
belongs to $\Ent_n$, and $C$ contains the nonnegative orthant.
Consequently $r_\FF(G)\in C$ without taking any closure.

\topic{When the inequality is strict}
Call a host exceptional if its components with edges are complete
bipartite. On such a host with an edge, $r_\FF(G)=0$. Indeed, for a
connected pattern with part sizes $a,b'$ the contribution to the count
from a component $K_{s,t}$ is $s^at^{b'}+t^as^{b'}$.

In every other host we show that the last inequality in
\eqref{jensen} is strict in \emph{every} coordinate. There are vertices
$x,t$ with a common neighbour $y$ and $N_G(x)\not\subseteq N_G(t)$.
Otherwise any two vertices sharing a neighbour have identical
neighbourhoods. For any edge $xy$ this would make $N_G(y),N_G(x)$
the two disjoint parts of its complete bipartite component.

Map all added left vertices to $x$ and all added right vertices to
$y$. The old left choices are exactly $A=N_G(y)$ and the right ones
are $B=N_G(x)$. All variable tuples have positive block weight since
every right vertex can use $y$. In particular this $\alpha$ has
positive reference probability. Set $w(u)=|B\cap N_G(u)|$ for
$u\in A$, so $0<w(t)<w(x)$. For the constant tuple $(u,\ldots,u)$
the ordinary block has weight $w(u)^{2^n+nr}$, from $2^n$ occurrences
and $nr$ leaves.

Consider the reserved pair identified on \emph{all} coordinates in
$P_j$. Its variables already have degree $2r$ before padding, hence
have no leaves. The true weight of this pair at the same tuple is
$w(u)^{2\cdot 2^n}$. The assignment used in Lemma~\ref{partition}
samples its shared tuple from the ordinary block law. This differs
from the normalized pair weight, by comparing $u=x$ and $u=t$,
since $nr>2^n$ for $n=2N\ge2$. The pair is independent of the other
blocks under both laws. The variational inequality in that lemma
can be an equality only for the normalized weights, by strict
concavity of $\log$ and the support restriction. It is therefore
strict for this $\alpha$ in every row. We have proved
\begin{equation}\label{strict}
 r_\FF(G)\ \in\ E(\Ent_n)+\R_{>0}^d\ \subseteq\ \operatorname{int} C
 \qquad\text{for every nonexceptional }G .
\end{equation}

\topic{Recovering the coloured counts}
For a quasi-uniform law use the equality target of
Lemma~\ref{partition}, keeping the state sets disjoint.
Add just one state of type $\ell+1$ for \emph{all} added vertices.
Give all interactions involving that state weight one, including
its self-interaction, and all unspecified old interactions weight
zero. We now allow every source vertex to choose any state.

Set $D_{\ell+1}=D_\ell+1$ as a lower bound for added degrees.
For $1\le c\le\ell+1$ use the line
\[
 \phi_c(t)=2D_c t-D_c^2=t^2-(t-D_c)^2 .
\]
At degree $D_c$ the unique highest line is $c$, and on
$[D_{\ell+1},\infty)$ the last line wins uniquely.
For $M>1$ multiply a state activity of type $c$ by $M^{-D_c^2}$
and an interaction of types $c,c'$ by $M^{2D_c+2D_{c'}}$.
An assignment of types $\tau$ then has exponent
$\sum_v\phi_{\tau(v)}(\deg v)$. Its maximum is the same for all
the graphs, by the common degree data. The coefficient at the
maximum is exactly $q_j>0$, since each old colour is forced and
all added vertices have just one maximizing state.

\newpage
Normalize the activities by their total and the interactions by
their maximum. This costs the same factor for each graph since
orders and edge counts agree. The result is a finite probability
space with symmetric kernel $U_M$ in $[0,1]$. For any such kernel
write $t(F,U)=\E\prod_{vw\in E(F)} U(Y_v,Y_w)$ with independent
samples $Y_v$. The leading terms give
\begin{equation}\label{limit}
 \lim_{M\to\infty}r_\FF(U_M)=E(h_X),
\end{equation}
using the same ratio notation for kernels. We next replace these
weighted targets by simple graphs with the announced restrictions.

\section{Regular bipartite hosts}\label{sec:regular}
Biregularity reductions for the edge-density bound are studied by
Coregliano and Razborov \cite{cr}. Here we need to retain a finite
list of ratios simultaneously. For this purpose we concentrate a
kernel on a small part of the space.

\begin{lemma}\label{regular}
Let $F_0,\ldots,F_d$ be connected bipartite graphs of the same order
$v$ and size $e$, each of minimum degree at least two, with $e>v$.
For every symmetric nonnegative kernel $U$ on a finite probability
space with all the indicated densities positive, $r_\FF(U)$ is a
limit of $r_\FF(G)$ with $G\in\HH_b$, for every fixed $b$.
\end{lemma}
\begin{proof}
By continuity of the finite sums it suffices to approximate positive
rational kernels with positive rational state masses. Discard null
states first. Scale the kernel so that all its row means
$d(x)=\E_y U(x,y)$ are less than $1/2$. This preserves the ratios.
Write $\bar d=\E_x d(x)$. Give the old space mass $\eps$, keeping
its relative masses, and one new state $*$ mass $1-\eps$. For small
rational $\eps>0$ define a symmetric kernel by
\[
 K(x,y)=U(x,y)/\eps,\qquad
 K(x,*)=\frac{1-d(x)}{1-\eps},\qquad
 K(*,*)=\frac{1-\eps(1-\bar d)/(1-\eps)}{1-\eps}.
\]
Its row means are one and the entries involving $*$ are positive
and bounded as $\eps\to0$. For a pattern $F$ the term using only
old states is $\eps^{v-e}t(F,U)$. If precisely the nonempty set
$A\subseteq V(F)$ uses $*$, write $m(A)$ for the number of edges
meeting $A$. Its contribution is
$O(\eps^{v-e+m(A)-|A|})$. For proper $A$ we have
\[
 2m(A)=\sum_{a\in A}\deg_F(a)+|E_F(A,V(F)\setminus A)|>2|A|,
\]
by the minimum degree and connectedness. For $A=V(F)$ use $e>v$.
Thus $r_\FF(K)\to r_\FF(U)$. The common powers cancel before
taking the limit.

Fix $\eps$ and rescale $K$ by one positive rational number to make
all entries strictly between zero and one. Split states into equal
classes using rationality, repeating if necessary to obtain $q\ge b$
classes. The resulting symmetric rational matrix $(p_{ij})$ has
constant row and column sums. For a growing multiple $m$ of all
denominators put $s=m^2$. On each side of a bipartite graph take
$q$ classes indexed internally by $\Z/s\Z$. Join $(i,x)$ on the
left to $(j,y)$ on the right when $y-x\in A_{ij}$. For each ordered
pair independently choose $A_{ij}$ uniformly of size $s p_{ij}$
subject to containing
\[
 B_m=\{0,\ldots,m-1\}\ \cup\ \{0,m,\ldots,(m-1)m\}.
\]
This is possible for large $m$. Every vertex has degree
$s\sum_j p_{1j}$. Since $B_m-B_m=\Z/s\Z$ (write residues as
$am-r$ with $0\le r<m$), any two vertices on the same side have a
common neighbour in \emph{each} opposite class. After fewer than $b$
deletions this still gives a common neighbour for each surviving
pair, and every surviving vertex has a neighbour. Thus the graph
belongs to $\HH_b$.

It remains to check that the compulsory differences and exact
degrees do not change the limit. Map the two sides of $F$ to the
designated sides independently and uniformly, and let $Z_F$ be the
success probability given the sampled graph. Conditional on the
class choices, the internal residues are independent and uniform.
Each edge difference is uniform. Two distinct edges using the same
class pair have equal differences with probability $1/s$, since
some endpoint occurs in only one edge. Except with probability
$O_F(|B_m|/s+1/s)$ the required differences avoid $B_m$ and are
distinct within each pair. For $a$ such differences in pair $ij$
the inclusion probability is
\[
 \prod_{\ell=0}^{a-1}
 \frac{sp_{ij}-|B_m|-\ell}{s-|B_m|-\ell}
 \ \longrightarrow\ p_{ij}^a .
\]
Independence over pairs gives $\E Z_F\to t(F,p)$, using uniform
classes for $p$. Applying the calculation to two disjoint copies
gives $\E Z_F^2\to t(F,p)^2$, so one sequence works for the finite
list. Each connected pattern has just two orientations into the
host sides. The reverse orientation has the same limit by symmetry
of $p$. Hence the ordinary densities tend to $2^{1-v}t(F,p)$,
with a common factor. Successive approximation proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{transfer}]
The constructed patterns have minimum degree at least three, hence
$e>v$. Lemma~\ref{regular} applied to \eqref{limit} puts $E(h_X)$
in the closure of the ratios on $\HH_b$ for each quasi-uniform law.
By Lemma~\ref{bal} their closed conic hull contains $L(\Ent_N)=C$
after the preliminary enlargement. The opposite inclusion after
closure follows from \eqref{jensen}.

For the single-scalar assertion approximate a finite conic combination
by one with coefficients $a_i/q$, where $a_i$ are nonnegative
integers and $q>0$ is an integer. In the categorical product two
tuples are adjacent precisely when they are adjacent in each
coordinate. Homomorphisms into it are tuples of homomorphisms,
so the ratio vectors add. For a nonzero combination take $a_i$
copies of the corresponding hosts in this product and rescale its
vector by $1/q$. The product has an edge but may be disconnected.
Apply Lemma~\ref{regular} to its adjacency matrix with uniform
masses to approximate its vector in $\HH_b$. Take $s=0$ for zero.

By \eqref{strict} and the exceptional case, both finite conic hulls
in \eqref{interior} are contained in $\{0\}\cup\operatorname{int}(\cl C)$.
Conversely, surround any point of $\operatorname{int}(\cl C)$ by
a small full-dimensional simplex with vertices there and the point
strictly inside. The single-scalar assertion lets us perturb each
vertex into the smaller conic hull while keeping the point inside,
by continuity of barycentric coordinates. This proves \eqref{interior}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Chen's stated theorem to $D\cup\{e_1,\ldots,e_d\}$ and then
Theorem~\ref{transfer}. The closed image already contains the
orthant, so $\cl(L(\Ent_N)+\pos^d)=\cl C_D$. Since $N$ depends only
on $d$, the bounds are uniform in the program. This proves
\eqref{interior} and the closure assertion of \eqref{raw}.
The same simplex argument applied to the dense convex set $C_D$
puts $\operatorname{int}(\cl C_D)$ in $C_D$, proving the remaining
inclusion in \eqref{raw}.
On hosts with an edge, \eqref{comp} says
$\langle\lambda,r_\FF(G)\rangle\ge0$. By continuity and homogeneity,
testing on $\HH_b$ already imposes every constraint in
\eqref{systems}. Conversely each such $\lambda$ is nonnegative on
$C_D$ and hence on $\cl C_D$ as a linear functional. For nonzero
valid $\lambda$ the positive slack in \eqref{strict} gives strict inequality off the
exceptional hosts. Edgeless hosts give equality too.

For the converse start with arbitrary patterns, even disconnected
or nonbipartite. It suffices to use hosts with all densities positive.
Indeed, replace each host vertex by $m$ independent twins, with
complete adjacency across each old edge, and add a disjoint fixed
clique large enough for all patterns. The blow-up alone preserves
densities and the probability that a random map uses the clique
tends to zero. All densities are now positive. For fixed exponents
both sides of \eqref{comp} are continuous, including at zero with
our convention.

\newpage
Enumerate pairs of positive-count hosts $G$ and precisions $2^{-l}$.
Output rational upper bounds on $r_\FF(G)$ within that precision
coordinatewise. For $a>0$ rational use
$\log a=2\sum_{k\ge0}u^{2k+1}/(2k+1)$ with $u=(a-1)/(a+1)$
and a geometric tail bound. Nonnegative weights preserve the upper
bounds and taking limits recovers the original tests.
\end{proof}

\topic{The individual edge bound}
For completeness we verify the special case of \cite{cfs} used here,
by a logarithmic argument related to \cite{ls}. Suppose $F$ has no
isolates and a left vertex joined to the entire right side $T$.
In a host of order $s$ and positive edge density $p$, choose its
image $X$ with probability $\deg(x)/(s^2p)$, then choose the images
$Y_t$ for $t\in T$ independently and uniformly among its neighbours.
Write $D=\E\log\deg(X)$. Convexity of $u\log u$ gives $D\ge\log(sp)$.
For any nonempty $A\subseteq T$,
\[
 H(X,Y_A)=\log(s^2p)+(|A|-1)D
 \ \ge\ (|A|+1)\log s+|A|\log p .
\]
Since $H(Y_A)\le |A|\log s$, the expected log size of the common
neighbourhood of $Y_A$ is at least $H(X\mid Y_A)\ge\log s+|A|\log p$.
Now choose each remaining left image independently given $X,Y_T$,
uniformly in the common neighbourhood required by its incident
edges. This set always contains $X$. Adding the conditional entropies
to $H(X,Y_T)$ gives at least $v(F)\log s+e(F)\log p$. The entropy is
at most $\log\hom(F,G)$, as required. The zero edge case is immediate.

\section{Two patterns and three patterns}
Among closed cones containing the orthant, exactly the closed conic
hulls of c.e.\ rational sets occur as closed conic hulls of log ratios.
Indeed, if the original hull contains the orthant then all the rounded
vectors above belong to it and recover the original ones in the limit.

\begin{corollary}\label{pairs}
Universal validity of $t(F_1,G)\ge t(F_0,G)$ is co-r.e.-complete
even with the pattern restrictions of Theorem~\ref{main}. The same
holds for validity restricted to $\HH_b$.
\end{corollary}
\begin{proof}
A strict counterexample is enumerable by exact finite counting,
also when the host restrictions are imposed. Given a program, in
dimension one print $-1$ if it halts and nothing otherwise.
Theorem~\ref{main} makes weight one valid exactly for nonhalting.
The graph construction terminates in either case. This gives the
computable many-one reduction from the complement of the halting
problem, with the stated restrictions on its outputs.
\end{proof}

\begin{corollary}\label{threshold}
Let $\alpha\in[0,\infty]$ be the limit of a computable increasing
sequence of nonnegative rationals, allowing repetitions. There are
three patterns as in Theorem~\ref{main} with
$t(F_2,G)\ge t(F_0,G)$ for every host, for which the finite $s\ge0$
satisfying
\begin{equation}\label{triple}
 t(F_1,G)t(F_2,G)^s\ge t(F_0,G)^{1+s}\quad\text{for all }G
\end{equation}
are precisely $s\ge\alpha$. The possible thresholds under this
monotonicity assumption are exactly these lower semicomputable
values. The realization works also on $\HH_b$.
\end{corollary}
\begin{proof}
For approximations $\alpha_k$ list $(-\alpha_k,1)$. Testing weights
$(0,1)$ and $(1,s)$ gives the two assertions, including the empty
range for $\alpha=\infty$. Conversely for any monotone triple
the positive-count tests suffice by the blow-up argument. Each
defines a closed upper interval in $s\ge0$, possibly empty. Enumerate
all nonnegative rationals at which a host gives a strict violation,
clearing denominators to use only integer powers. The running
maximum starting at zero converges to the threshold.
\end{proof}

\topic{A noncomputable threshold}
Number programs from one and sum $4^{-m}$ over the
halting indices $m$. Dovetailing gives lower approximations. A
computable sum would decide each successive bit of membership,
since the tail after $m$ is at most $4^{-m}/3$. This gives a fixed
triple with a noncomputable threshold. Even under the promise
$\alpha\in\{1,2\}$, computing $\alpha$ is undecidable. Start at one
and switch to two if a given program halts.

\section{Arithmetic in four patterns}\label{sec:logic}
A single ternary predicate for valid weights can encode both the
nonhalting test and quantification over arbitrary sets of integers.
We use the idea of choosing a unit in an additive structure from
Chen \cite[Corollary 11]{images}.

\begin{theorem}\label{logic}
For each $b$ there are four fixed patterns as in
Theorem~\ref{main} such that, with $S=S(\FF)$,
\[
 (1,n,n^2)\in S\quad\Longleftrightarrow\quad
 \text{program }n\text{ does not halt}\qquad(n\ge2).
\]
The first-order theory of $(\R,+,<,S)$ is computably many-one
interreducible with true second-order arithmetic under full
semantics. For each fixed list of at most three patterns, the theory
is Turing reducible to the ordinary halting problem. Some triple
attains this Turing degree.
\end{theorem}
\begin{proof}
Use a numbering of programs starting at two, and put
$T=([0,1]\cap\Q)\cup\Z_{>0}$. In addition to nonnegativity,
impose on $(x,y,z)$ the c.e.\ system
\begin{align}
 z&\ge 2ty-t^2x &&(t\in T),\label{tangent}\\
 z&\ge 2my-(m^2-1/4)x &&(m\ge2\text{ halting}).\label{raised}
\end{align}
Apply Theorem~\ref{main}. At $(1,n,n^2)$ the slacks are
$(n-t)^2$ and $(n-m)^2-1/4$, respectively, proving the first
claim. In particular the very same graphs give the comparison
\[
 t(F_1,G)t(F_2,G)^n t(F_3,G)^{n^2}
 \ \ge\ t(F_0,G)^{1+n+n^2}
\]
universally precisely on the nonhalting inputs.

\topic{Multiplication}
Choose a positive real as unit. By homogeneity rescaling is an
automorphism of the additive structure with $S$, so first use unit
one. For $x>0,y\ge0$ let $g(x,y)$ be the least $z$ with
$S(x,y,z)$. This is first-order definable by membership and
minimality. It is finite since the integer expressions tend to
$-\infty$. On $0\le y\le x$ one has
\[
 g(x,y)=y^2/x.
\]
Indeed, subtracting a tangent from this value gives
$x(t-y/x)^2$, with infimum zero on the rational interval.
For $m\ge2$ even the raised line stays below the value since
$m-y/x\ge1$. For $a,b',c\ge0$, take $x>0$ at least both $a+b'$
and $c+1$. Then
\[
 g(x,a+b')-g(x,a)-g(x,b')
   =g(x,c+1)-g(x,c)-g(x,1)
 \quad\Longleftrightarrow\quad ab'=c .
\]
The two sides are $2ab'/x$ and $2c/x$. An existential choice of
$x$ suffices. Additive inverses and signs give multiplication on
all reals.

\topic{Positive integers}
On $y\ge1$, the lines for $t\in[0,1]$ are dominated by the line
for $1$. The remaining envelope for $g(1,y)$ consists of lines
$2ny-n^2+\eta_n$ with $n\ge1$ integral and
$\eta_n\in\{0,1/4\}$, taking the higher intercept when available.
Each wins throughout $n<y<n+1/4$. Indeed its advantage over the
line for $m\ne n$ is at least
$(m-n)^2-|m-n|/2-1/4>0$.
On any bounded interval only finitely many of these lines can win,
by the negative quadratic term. It follows that $u$ is a positive
integer exactly when there exist $1\le a<c$ and $v\in\R$ such
that $g(1,y)=2uy+v$ for every $a<y<c$. A finite set of distinct
lines cannot cover a segment of another line. This formula uses
only the field operations just defined and the given predicate.

\newpage
\topic{Full semantics}
Adjoin zero to the defined positive integers. Every subset
$A\subseteq\N=\{0,1,\ldots\}$ has a real code
$\sum_{n\in A}4^{-n-1}$. For any code $0\le r<1$ interpret
membership of $n$ by the residue one modulo four of
$\lfloor 4^{n+1}r\rfloor$. For the displayed codes the tail
after shifting is at most $1/3$, so every set is represented.
Use extensional equality of codes. The floor is definable with
integer quantifiers. To see explicitly that powers are definable,
a finite list $a_0,\ldots,a_k$ of naturals can be stored as the
remainders of one integer modulo $1+(i+1)B$ for $0\le i\le k$.
Choose $B$ larger than all entries and divisible by $1,\ldots,k+1$.
The moduli are pairwise coprime, since a common prime would divide
the difference of the indices and hence $B$. The Chinese remainder
theorem gives the storage integer. Thus one can quantify over a
list starting at one with each entry four times the preceding one
and read its last entry, using just integer arithmetic.

This translates number and set quantifiers effectively. Existentially
quantify the positive unit at the start of the translation, since
all choices give isomorphic interpretations. Conversely one can
represent reals in full second-order arithmetic by sets coding
rapidly converging rational sequences, with equality, addition and
order arithmetical on these codes. Conditions \eqref{tangent} and
\eqref{raised} are arithmetical too, by quantifying over finite
enumeration stages. Translating each real quantifier to a quantifier
over such codes gives the reverse reduction.

\topic{At most three patterns}
By Theorem~\ref{main} a binary weight predicate cuts the segment
$(t,1-t)$, $0\le t\le1$, in an intersection of rational closed
half-intervals. The tests printed in the first $k$ steps give
nested rational intervals, allowing empty ones. If the intersection
is empty then some finite stage is empty by compactness and the cone
is just the origin. Otherwise their endpoints converge monotonically
to $\ell,r$ with arithmetical real codes. The cone is given by
\[
 x,y\ge0,\qquad \ell(x+y)\le x\le r(x+y).
\]
The unary case gives just the origin or the nonnegative ray.
Eliminate quantifiers in these linear formulas
by putting each quantifier-free part in disjunctive normal form.
Split equalities and disequalities into weak or strict bounds.
After deciding coefficient signs, an existential variable in a
conjunction has upper and lower bounds. Require each lower bound
to be at most each upper bound, strictly if either bound is strict,
and keep all independent constraints. This also covers missing
bounds. Negation treats universal quantifiers. We need only signs
of polynomials over $\Q$ in the endpoints, testing denominators
before division.

For a \emph{fixed} pair $\ell,r$ the zero tests are decidable.
Choose a maximal algebraically independent subtuple. Arithmetic
in its rational function field is symbolic, with equality tested
by clearing denominators. Adjoin each remaining endpoint in turn,
using its minimal polynomial over the preceding field. Reduction
modulo that polynomial gives unique remainders, and the Euclidean
algorithm gives inverses. These finitely many polynomial descriptions
can be built into the algorithm. We do not extract them uniformly
from the patterns. A halting oracle computes both endpoints by
deciding whether a monotone approximation ever passes a given
rational bound strictly in its direction of convergence.
Once zeros have been recognized, approximation decides all other signs.

Conversely take the triple for the halting sum following
Corollary~\ref{threshold}. For $p\ge0,q>0$ integral, the sentence
$\exists x>0\,\exists y\,(qy=px\ \land\ S(x,y))$ tests
$p/q\ge\alpha$ by homogeneity, using only repeated addition.
Bisection recovers the sum and hence the halting set. This proves
sharpness. Full second-order truth exceeds this degree, since it
can express halting of machines with a halting oracle by quantifying
over the set of halting inputs and specifying it by finite computation
histories. The diagonal argument rules out deciding that oracle
halting problem with the same oracle.
\end{proof}

\noindent{\footnotesize
This preprint was developed and written with OpenAI Codex under
Mack Grenfell's direction. The arguments have had no human mathematical
review or peer review. The graph construction has not been formally
verified. We use Chen's universal image theorem as stated and make
no claim of priority.}
\end{document}